\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalize]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}

\title{Exponential lower bounds for Patk\'os's constant $\beta(q)$}
\author{V.\,R.~Alagappan\\[2pt]\small Indian Institute of Science Education and Research (IISER) Tirupati}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For a family $\mathcal F$ of sets and disjoint sets $A,B$, let $\mathcal F(A,B)$ be the
members containing $A$ and avoiding $B$, and let $\beta_{p,q}(\mathcal F)$ be the least
size of $\mathcal F(A,B)$ over all disjoint $A,B$ with $|A|=p$ and $|B|=q$. Patk\'os
showed that the maximum of $\beta_{0,q}$ over intersecting $(q+1)$-uniform families on
$[n]$ is a constant $\beta(q)$ for all large $n$, and identified determining $\beta(q)$
as the main problem left open. Only the values $\beta(1)=1$ and $\beta(2)=2$, which follow from his results, and the upper bound
$\beta(q)\le(q+1)^{q+1}$ were known. We prove $\beta(2m)\ge m^m$ for $m\ge1$ and
$\beta(2m-1)\ge(m-1)^{m-1}$ for $m\ge2$. Hence
$\tfrac q2\log q-O(q)\le\log\beta(q)\le q\log q+O(q)$, so $\beta(q)$ grows
exponentially and the exponent is now known up to a factor of two. The families are the
tournament constructions of Frankl, Ota and Tokushige. The new ingredient is a
deterministic minimisation lemma, which shows that every $q$-set misses many members.
As a by-product we obtain an infinite family of counterexamples to a question on
MathOverflow about covering-type designs.
\end{abstract}

\section{Introduction}

For $\mathcal F\subseteq2^{[n]}$ and disjoint $A,B\subseteq[n]$ put
$\mathcal F(A,B)=\{F\in\mathcal F:A\subseteq F,\ F\cap B=\emptyset\}$ and
\[
\beta_{p,q}(\mathcal F)=\min_{\substack{|A|=p,\ |B|=q\\ A\cap B=\emptyset}}|\mathcal F(A,B)|,\qquad
\beta_{p,q}(n,k)=\max\Bigl\{\beta_{p,q}(\mathcal F):\mathcal F\subseteq\tbinom{[n]}{k}\text{ intersecting}\Bigr\}.
\]
These quantities interpolate between the size ($p=q=0$), minimum degree ($p=1,q=0$),
diversity ($p=0,q=1$) and sturdiness ($p=q=1$) of intersecting families; see Patk\'os
\cite{Patkos25} and Frankl--Wang \cite{FW24} for sturdiness. Patk\'os
\cite[Section 3]{Patkos25} proved that for fixed $q$ the value $\beta_{0,q}(n,q+1)$ does
not depend on $n$ once $n$ is large, called this constant $\beta(q)$, and showed that it
governs the asymptotics of $\beta_{p,q}(n,k)$ for all fixed $p,q,k$ with $k\ge p+q+1$.
He determined $\beta_{p,1}$ and $\beta_{p,2}$ asymptotically, which gives $\beta(1)=1$ and $\beta(2)=2$, and noted
$\beta(q)\le m(q+1)$, where $m(k)$ is the largest size of a $k$-uniform intersecting
family with covering number $k$. By the Erd\H{o}s--Lov\'asz bound
$m(k)\le k^k$ \cite{EL75}, $\beta(q)\le(q+1)^{q+1}$; sharper estimates for $m(k)$ are in
\cite{AR16,FWYZ26}. No general lower bound beyond $\beta(q)\ge1$ was known. The
tournament families of Frankl, Ota and Tokushige used below also appear in recent work
of Patk\'os on a different quantity, the constant $b(t)$ in their conjecture on covers of
intersecting families \cite{Patkos26}; that work does not concern $\beta(q)$.

\begin{theorem}\label{thm:A}
For every $m\ge1$, $\beta(2m)\ge m^m$, and for every $m\ge2$,
$\beta(2m-1)\ge(m-1)^{m-1}$. Consequently, for all $q\ge2$,
\[
\tfrac q2\log q-O(q)\ \le\ \log\beta(q)\ \le\ q\log q+O(q).
\]
\end{theorem}

Combined with \cite[Theorem 1.4]{Patkos25}, which states
$\beta_{p,q}(n,k)=(\beta(q)+o(1))\binom{n-2q-p-1}{k-p-q-1}$ as $n\to\infty$ for fixed
$p,q,k$ with $k\ge p+q+1$, Theorem~\ref{thm:A} gives explicit exponential leading constants,
e.g.\ $\beta_{p,2m}(n,k)\ge(m^m-o(1))\binom{n-4m-p-1}{k-p-2m-1}$.

\section{The construction}

\paragraph{Tournaments.} If $k=2m+1$, let $T$ be the cyclic regular tournament on
$\Z_k$, with $i\to j$ iff $j-i\in\{1,\dots,m\}\pmod k$; every outdegree is $m$. If
$k=2m$, delete one vertex from the cyclic regular tournament on $\Z_{2m+1}$. In the
resulting \emph{balanced} tournament, $m$ vertices (the $A$-vertices) have outdegree
$m$ and $m$ vertices (the $B$-vertices) have outdegree $m-1$.

For a tournament $T$ on $k$ vertices write $N^+(i)$ for the out-neighbourhood and
$d^+(i)=|N^+(i)|$, and take pairwise disjoint sets $X_1,\dots,X_k$ with
$|X_i|=k-d^+(i)>0$. Following Frankl, Ota and Tokushige \cite{FOT95,FOT96}, let
\begin{equation}\label{eq:F}
\mathcal F(T)=\bigcup_{i=1}^{k}\Bigl\{X_i\cup\{x_j:j\in N^+(i)\}\ :\ x_j\in X_j\text{ for each }j\in N^+(i)\Bigr\}.
\end{equation}
Every member has size $|X_i|+d^+(i)=k$.

\begin{lemma}\label{lem:tau}
Let $T$ be a tournament on $k\ge2$ vertices with all $d^+(i)\le k-1$. Then
$\mathcal F(T)$ is intersecting and has covering number $\tau(\mathcal F(T))=k$.
\end{lemma}

\begin{proof}
Two members from the same group $i$ both contain $X_i$. Members from groups $i\ne j$
with $i\to j$ meet in $X_j$, since the first contains a point of $X_j$ and the second
contains all of $X_j$. Any member is a cover, so $\tau\le k$.

Suppose $C$ is a cover with $|C|\le k-1$. Put $A=\{i:C\cap X_i\ne\emptyset\}$ and
$B=\{i:X_i\subseteq C\}$, with $a=|A|$, $b=|B|$. If $i\notin A$, then $C$ meets every
member of group $i$ only if $X_j\subseteq C$ for some $j\in N^+(i)$ (otherwise choose
$x_j\in X_j\setminus C$ for all $j\in N^+(i)$). So every $i\notin A$ has an arc into $B$.
If $B=\emptyset$ then $A$ is everything and $|C|\ge k$. Otherwise, as the $X_i$ are
disjoint,
\[
|C|\ \ge\ \sum_{i\in B}|X_i|+|A\setminus B|\ =\ a+b(k-1)-\sum_{i\in B}d^+(i).
\]
Arcs from $B$ go to $A\setminus B$ (at most $b(a-b)$), inside $B$ (exactly
$\binom b2$), or to $V\setminus A$. Each of the $k-a$ vertices outside $A$ sends an arc
into $B$, so at most $b(k-a)-(k-a)$ arcs go from $B$ to $V\setminus A$. Hence
$\sum_{i\in B}d^+(i)\le b(a-b)+\binom b2+(b-1)(k-a)$, and substituting,
$|C|\ge k+\binom b2\ge k$, a contradiction.
\end{proof}

\section{The minimisation lemma}

Let $B$ be a $(k-1)$-set inside $\bigcup_iX_i$ and $b_i=|B\cap X_i|$. A member of group
$i$ avoids $B$ iff $b_i=0$ and its chosen point of each $X_j$, $j\in N^+(i)$, lies outside
$B$. So the number of members avoiding $B$ is
\begin{equation}\label{eq:phi}
\Phi_T(b)=\sum_{i:\,b_i=0}\ \prod_{j\in N^+(i)}\bigl(|X_j|-b_j\bigr),
\end{equation}
to be minimised over integer vectors with $0\le b_i\le|X_i|$ and $\sum_ib_i=k-1$.

\begin{lemma}[compression]\label{lem:compress}
Fix the zero set $Z=\{i:b_i=0\}$ and the sum. Among integer vectors with $b_j\ge1$ for
$j\notin Z$, $\Phi_T$ attains its minimum at a vector in which all but at most one
positive coordinate $b_j$ lies in $\{1,|X_j|\}$.
\end{lemma}

\begin{proof}
With $y_j=|X_j|-b_j$, $\Phi_T$ is a multilinear polynomial with nonnegative coefficients
in the variables $y_j$ ($j\notin Z$), subject to a fixed sum. If two variables
$y_a,y_b$ are strictly inside their ranges, replace them by $(y_a+t,y_b-t)$. Each
monomial is affine in $t$ or a positive multiple of $(y_a+t)(y_b-t)$, so $\Phi_T$ is a
concave function of $t$ and is minimised at an endpoint of the allowed interval, where
one of the two variables reaches a bound. Iterate.
\end{proof}

\begin{lemma}[odd $k$]\label{lem:odd}
Let $T$ be the regular tournament on $k=2m+1$ vertices, so $|X_i|=m+1$. For every
admissible $b$ with $\sum b_i=2m$, $\Phi_T(b)\ge m^m$.
\end{lemma}

\begin{proof}
For $m=1$ this says only that $\Phi_T\ge1$, which holds since $\tau=k$. Let $m\ge2$ and
compress by Lemma~\ref{lem:compress}. Two coordinates cannot both equal $m+1$. Let $r$ be the
number of zero coordinates and $p=k-r$ the number of positive ones.

\emph{Case 1: no coordinate equals $m+1$.} The positive coordinates are $p-1$ ones and
one value $w$, and $p-1+w=2m$ gives $w=r$, so $1\le r\le m$. Let $v$ be the exceptional
coordinate. A zero $i$ with $i\not\to v$ has all out-neighbours of value $0$ or $1$, so
its summand is at least $m^m$. A zero $i$ with $i\to v$ contributes at least
$(m+1-r)m^{m-1}$. If some zero avoids $v$ we are done. Otherwise all $r$ zeros point to
$v$, so $r\le\operatorname{indeg}(v)=m$ and
$\Phi_T\ge r(m+1-r)m^{m-1}\ge m^m$, since $r(m+1-r)\ge m$ for $1\le r\le m$.

\emph{Case 2: one coordinate $v$ equals $m+1$.} The other positive coordinates are
$p-2$ ones and one value $w$ at a coordinate $u$, with $w=m+1-p\ge1$, so $p\le m$ and
$r=m+w$. Zeros pointing to $v$ contribute $0$. Let $Q$ be the zeros not pointing to $v$;
since $\operatorname{indeg}(v)=m$, $|Q|\ge r-m=w\ge1$. A member of $Q$ not pointing to
$u$ contributes at least $m^m$. If all of $Q$ point to $u$, then
$\Phi_T\ge w(m+1-w)m^{m-1}\ge m^m$.
\end{proof}

\begin{lemma}[even $k$]\label{lem:even}
Let $T$ be the balanced tournament on $k=2m$ vertices, $m\ge2$, so $|X_i|=m$ for
$A$-vertices and $|X_i|=m+1$ for $B$-vertices. For every admissible $b$ with
$\sum b_i=2m-1$, $\Phi_T(b)\ge(m-1)^{m-1}$.
\end{lemma}

\begin{proof}
Compress. Two coordinates cannot both be at their upper bounds, as $2m>2m-1$. Let $r$
be the number of zeros.

\emph{Case 1: no coordinate is at its upper bound.} The positive coordinates are $p-1$
ones and one value $w$ at $v$, with $w=r$ and $1\le r\le|X_v|-1$. A zero $i\not\to v$ has
at least $m-1$ out-neighbours, each giving a factor at least $m-1$, so it contributes at
least $(m-1)^{m-1}$. A zero $i\to v$ contributes at least $(|X_v|-r)(m-1)^{m-2}$. If all
$r$ zeros point to $v$, $\Phi_T\ge r(|X_v|-r)(m-1)^{m-2}\ge(|X_v|-1)(m-1)^{m-2}\ge(m-1)^{m-1}$.

\emph{Case 2: one coordinate $v$ is at its upper bound $s_v\in\{m,m+1\}$.} The other
positive coordinates are $p-2$ ones and a value $w$ at $u$, with
$w=2m+1-s_v-p$ and $1\le w<s_u$ when $p\ge2$. Let $Q$ be the zeros not pointing to $v$.
If $v$ is an $A$-vertex (indegree $m-1$), then $r=m-1+w$; if $v$ is a $B$-vertex
(indegree $m$), then $r=m+w$; in both cases $|Q|\ge w\ge1$. A member of $Q$ not pointing
to $u$ contributes at least $(m-1)^{m-1}$. Otherwise
$\Phi_T\ge w(s_u-w)(m-1)^{m-2}\ge(s_u-1)(m-1)^{m-2}\ge(m-1)^{m-1}$. The case $p=1$
forces $m=2$, $s_v=3$, and then the target bound is $1$, which holds as $\tau=k$.
\end{proof}

\section{Proof of \texorpdfstring{Theorem~\ref{thm:A}}{Theorem A}}

Let $q=2m$ and take the regular tournament on $k=2m+1$ vertices. The family
$\mathcal F=\mathcal F(T)$ is $k$-uniform and intersecting (Lemma~\ref{lem:tau}) on
$V_0=\bigcup X_i$, $|V_0|=(2m+1)(m+1)$. For every $q$-set $B\subseteq V_0$,
Lemma~\ref{lem:odd} gives at least $m^m$ members avoiding $B$. For $n\ge|V_0|$, regard
$\mathcal F$ as a family on $[n]$. If $B\subseteq[n]$ is a $q$-set, extend $B\cap V_0$ to
a $q$-subset $B'$ of $V_0$; members avoiding $B'$ avoid $B$, so $\beta_{0,q}(\mathcal F)\ge m^m$
on $[n]$, whence $\beta(2m)\ge m^m$. For $q=2m-1$, $m\ge2$, the balanced tournament on
$k=2m$ vertices and Lemma~\ref{lem:even} give $\beta(2m-1)\ge(m-1)^{m-1}$ in the same way.
The upper bound is $\beta(q)\le m(q+1)\le(q+1)^{q+1}$ \cite{Patkos25,EL75}.
\qed

\begin{remark}[sharpness]
The bounds are not sharp for small $q$: $\beta(2)=2$ while the construction gives $1$,
and for $q=3$ the projective plane of order $3$ gives $\beta_{0,3}\ge3$ while the balanced
construction gives $1$. For $q=4,6,8$ the minimum of $\Phi_T$ over all admissible
vectors equals $m^m=4,27,256$, and for $q=3,5,7$ it equals $(m-1)^{m-1}=1,4,27$
(exhaustive check, ancillary file), so Lemmas~\ref{lem:odd} and \ref{lem:even} are sharp for these
constructions. We do not claim that these values equal $\beta(q)$.
\end{remark}

\section{An infinite family answering a MathOverflow question}

\begin{theorem}\label{thm:B}
Let $m\ge2$ be even, $k=2m+1$, $v=(2m+1)(m+1)$ and $n=(v+1)/2$. There is a $k$-uniform
intersecting family $\mathcal F\subseteq\binom{[v]}{k}$, with $k\le n-1$, such that (1) $\bigcup\mathcal F=[v]$;
(2) $\tau(\mathcal F)=k$, i.e.\ every $(k-1)$-subset of $[v]$ is disjoint from some member;
(3) every $X\in\binom{[2n-1]}{2n-k}$ contains a member of $\mathcal F$; and
(4) $\mathcal F$ is not a Steiner system $S(k-1,k,2n-1)$.
\end{theorem}

\begin{proof}
As $m+1$ is odd, $v$ is odd and $v=2n-1$. Also $n-1-k=(2m^2-m-2)/2\ge2$ for $m\ge2$, so $k\le n-1$. Take $\mathcal F=\mathcal F(T)$ for the regular
tournament; (1) holds as each $d^+(i)\ge1$, and (2) is Lemma~\ref{lem:tau}. For (3), the
complement of $X$ has size $k-1$, so it is not a cover and some member lies inside $X$.
For (4), $|\mathcal F|=k(m+1)^m$, while a Steiner system would have
$\binom{v}{k-1}/k$ blocks. For $m=2$ these are $45$ and $273$. For $m\ge3$,
$\binom v{k-1}/k>(m+\tfrac32)^{2m}/(2m+1)>(2m+1)(m+1)^m$, using
$v/(k-1)>m+\tfrac32$; the last inequality follows from
$(m+\tfrac32)^{m}>(2m+1)^2$, which holds for $m=3,4$ by direct check and for
$m\ge5$ by growth.
\end{proof}

A question posted on MathOverflow in May 2025 \cite{MO492060}, unanswered as of December 2026,
considers intersecting families $\Gamma\subseteq\binom{[2n-1]}{k}$ with $k\le n-1$ satisfying (1) and (3), and
conjectures that they are Steiner systems $S(k-1,k,2n-1)$, as the Fano plane is for $(n,k)=(4,3)$; Theorem~\ref{thm:B} shows they
do not, for infinitely many parameters ($k\equiv1\pmod 4$). The smallest case is
$(n,k)=(8,5)$, with $45$ blocks on $15$ points.

\section*{Data and code availability}
The ancillary script \texttt{verify\_small\_cases.py} (pure Python) checks
Lemmas~\ref{lem:odd} and \ref{lem:even} exhaustively for $q\le8$, and checks by brute force that for
$m=2$ the family has $45$ members on $15$ points, is intersecting, has $\tau=5$ and has
$\beta_{0,4}=4$. Its output is \texttt{verify\_output.txt.log}. These are checks of small
cases, not part of the proof.

\section*{Use of AI tools}
The results, analysis and methods reported in this paper were produced entirely with
AI tools. Language models running on the Open Math OS research platform,
organised as research agents with shared memory, proposed the constructions, the proofs
and the computer checks. The coordinating agents ran on the open-weight models DeepSeek V4.1 Flash (checkpoint 1214), Kimi K3.1 Pro, GLM~5.3, GLM~5.3 Flash and GLM~5.4; some runs also used Mistral~5 Flash, whose weights are not public, so the results are not claimed to come from open-weight models alone. No human contributed to the mathematical content at this stage
of the research. The problems themselves were chosen by AI systems at the author's
prompting; most are open problems posed in the cited literature. The exact computations
were re-run with separately written code, also written by AI systems. The proofs were audited
for errors repeatedly with Claude Opus models. The author prompted the choice of
problems and reviewed the arguments presented here. The text of this paper was also
written mostly by AI systems, with minor changes by the author. Most of the work
reported here was carried out by AI systems. They are not listed as authors only because
arXiv and Hexagon require every author to be a person who can take responsibility for the work, and
the author accepts that responsibility.

\end{document}